\documentclass{amsart}
\usepackage[a4paper,hmargin=0.98in,vmargin=0.94in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\usepackage{graphicx}
\newcommand{\F}{\mathbb F}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\adj}{\operatorname{adj}}

\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf1}

\title[Online repair and congestion in Cayley networks]{Online Repair and Congestion in Cayley Networks}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{25 December 2026\quad Preprint}
\hypersetup{pdftitle={Online Repair and Congestion in Cayley Networks},pdfauthor={C. M. Hong},pdfsubject={Online selection, Cayley networks, additive energy, temporary failures, congestion}}
\begin{document}
\begin{abstract}
A representation of an offset in a finite abelian group defines a route at every source by translation. For cyclotomic columns in $\F_{p^6}$ we obtain a Poisson law for independent scalar choices in the covering window. We then give a deterministic online rule that represents nonzero requests by three fresh columns per request within each batch of size $\lfloor\gamma(p^2-p+1)\rfloor$, for fixed $0<\gamma<1/3$ and sufficiently large $p$. The rule tolerates temporary failures and controls every interval of $s$ requests at energy cost $O(s^r+s^{2r}/p^6)$ simultaneously for a fixed range of orders. Reserving recently used columns also bounds port loads across batch boundaries. On offsets requiring three hops, the online port load approaches the fractional offline optimum for long streams as the batch fraction tends to one third. For offline routing we obtain a group-valued obstruction to low congestion, a rounding bound and exact three-hop certificates.
Lean~4 verifies the unused-capacity obstruction and checks six routing certificates in the cyclic group of order $211$.
\end{abstract}
\maketitle
\section{Choosing representations under capacity constraints}\label{colsetup}
A sum $y=a+b+c$ specifies a route from each vertex $u$ of an
additive group to $u+y$. Translating the same three steps to all
sources makes each occurrence of a direction contribute exactly
one traversal to each directed edge in that direction. This identity
allows us to study two questions about the choice of representations.

In the online problem, a request arrives with a new set of unavailable
columns. We must choose its three directions immediately while limiting
reuse and the additive energy of the chosen directions. In the offline
problem all offsets and failures are known and we minimize maximum
edge load. A capacity condition obtained by summing in the group
detects obstructions that counting hops alone misses.

\paragraph{Results and dependencies.}
Theorem~\ref{random} identifies the covering window for independent
column choices. Theorems~\ref{rep}, \ref{interval} and \ref{locks}
develop the selection rule from a bound on the total repair cost
to simultaneous bounds on every time interval.
Corollary~\ref{rolling} converts temporary exclusions into a bound
on repeated port use, including across batch boundaries.
The offline analysis in Section~\ref{traffic} and following sections
applies to general finite abelian groups. It uses the same translation
identity, without any cyclotomic incidence assumption. Corollary~\ref{compare}
returns to cyclotomic traffic and compares the online rule directly
with an offline optimum that may split traffic fractionally.

\paragraph{The column model.}
Let $p$ be prime, $K=\F_{p^6}$, $N=p^6$, $h=p^2-p+1$, $H=\mu_h(K)$ and $S=\F_p^\times H$. A column is labeled by $x\in H$ and its possible atoms are $ax$, $a\in\F_p^\times$. Columns are disjoint since $\gcd(h,p-1)=1$. Given sets $C_x$ of scalars take
\[
 A=\bigcup_{x\in H} C_x x,\qquad
 r_A=\ind_A*\ind_A*\ind_A,\qquad E_3(A)=\sum_{y\in K}r_A(y)^2.
\]
Convolution uses counting measure, so $r_A$ counts ordered triples with repetitions. Our goal is $3A=K$ and $E_3(A)=O(N)$.

The scalar restriction matters in comparing energy estimates. Cardi \cite{Cardi} and MacKenzie \cite{MacK} report a double logarithmic loss for integer bases. MacKenzie also gives that loss for arbitrary cyclic moduli. Our additive group is $\mathbb F_p^6$, and each selected point must lie on one of the specified columns. The unrestricted cyclic construction does not supply such a selection.

A single scalar on each column is impossible even without the energy requirement. More generally,
\[
 \binom{|A|+2}{3}\ge N,\qquad E_3(A)\ge |A|^6/N
\]
are necessary by counting unordered triples and by Cauchy--Schwarz. Hence the mean number of atoms per column must be at least $6^{1/3}-o(1)$ and must stay bounded. A uniform bound at each column is a stronger design requirement. Under the omission theorem of the companion manuscript \cite{VI}, even varying $C_x$ inside a common bounded alphabet cannot work, since the resulting set is contained in a bounded union of cosets. The arguments below do not require that theorem.

\paragraph{Arithmetic inputs.}
The results that follow use the estimates in \cite[Theorems 1 and 5, Section 7]{IX}. For each nonzero $y$ there are $p^3/6+O(p^{5/2})$ unordered representations using three distinct columns from $S$. At most $p$ use any prescribed column. After any set of at most $\eta h$ columns is removed, $\eta<1/3$ fixed, at least $c_\eta p^3$ survive for all sufficiently large $p$, with $c_\eta>0$. Finally any target has at most three unordered representations from two distinct columns. For zero this follows from projective distinctness. For other targets the two terms lift to a rank-two matrix whose scalar diagonal is a root of a monic cubic. Each diagonal gives at most one unordered pair by the rank-two pencil of \cite[Lemma 3]{IX}. Indeed the two independent left factors and the two independent right factors give rank two. Each factor annihilates the corresponding kernel vector on its side, so the two rank-one summands lie in the same pencil. The cyclic Frobenius relation forces each kernel vector to have either no zero coordinates or all coordinates zero. The latter is impossible. The two rank-one lines in the pencil therefore determine the two summands up to order. All asymptotics are uniform in the indicated target choices.
Appendix~\ref{incproof} derives these estimates, including the
pair codegree used for temporary failures. In particular the
deletion estimate uses the sum of degree deviations. Using
only the maximum degree would lose a factor of two.

\section{A threshold for independent column choices}
Independently for each $x$, choose a random integer from $\{\lfloor k\rfloor,\lceil k\rceil\}$ of mean $k$, then choose $C_x$ uniformly among subsets of that size. The real parameter $k\ge1$ allows adjustment within the critical window. Throughout this section $k^3=O(\log p)$ and logarithms are natural. Let $Z$ count uncovered \emph{nonzero} targets. This convention avoids a special dependence at zero. For the full construction below, zero is handled separately.

\begin{theorem}\label{random}
For every fixed $\ell\ge1$ and distinct nonzero $y_1,\ldots,y_\ell$,
\[
 \Pr(y_1,\ldots,y_\ell\notin3A)
 =(1+o(1))\exp(-\ell k^3/6).
\]
If $\mu=(N-1)\exp(-k^3/6)$ tends to infinity, then $Z/\mu\to1$ in probability. If $\mu\to\lambda<\infty$, then $Z$ tends in distribution to a Poisson variable of mean $\lambda$. In particular $k^3=36\log p+6t$ for fixed $t$ gives $\Pr(Z=0)\to\exp(-e^{-t})$.
\end{theorem}
\begin{proof}
For each unordered representation of a listed target on three distinct columns, make one event requiring its three specified atoms. Different targets have disjoint lists of such representations. There are
$M=\ell(p^3/6+O(p^{5/2}))$ events of individual probability $\rho=(k/(p-1))^3$. Put $\Lambda=M\rho=\ell k^3/6+o(1)$. Events are adjacent when they share a column. Families without cross-adjacency depend on disjoint variables.

The maximum sum of probabilities in a closed neighborhood is $D\le (1+3\ell p)\rho$. Write $\Delta$ for the sum of joint probabilities over ordered pairs of distinct adjacent events. For fixed $j\le6$, the probability of requiring $j$ distinct atoms is at most $O((k/p)^j)$, by sampling without replacement in each column. There are $O_\ell(p^4)$ adjacent pairs in total. Those having no common atom thus contribute $O_\ell(k^6/p^2)$. For a fixed common atom, its removal leaves a two-column representation of the residual target, with at most three choices per target. Each event therefore has at most $9\ell$ neighbors sharing an atom. They require at least four distinct atoms jointly. Their contribution is $O_\ell(k^4/p)$. In particular $\Delta+D\Lambda=o(1)$.

Here is the avoidance estimate, following the argument in \cite{V}. For any event $F_i$ and any set $I$ of other events let $Q_I$ denote their avoidance. Induction on $|I|$ gives $\Pr(F_i\mid Q_I)\le\rho/(1-2D)\le2\rho$ for large $p$. Indeed remove the neighbors of $i$ from $I$, leaving a set $T$ independent of $F_i$. If any were removed, their conditional union probability given $Q_T$ is at most $2D$ by induction. If none were removed, independence suffices. Positivity of successive avoidance probabilities follows from the same upper bound.

For the reverse estimate put $R=I\setminus T$. Restoring the
removed neighbors gives the exact identity
\[
 \Pr(F_i\mid Q_I)=\frac{\rho-\Pr(F_i\cap Q_R^c\mid Q_T)}
                            {\Pr(Q_R\mid Q_T)} .
\]
The numerator is nonnegative and the denominator is at most one.
For $j\in R$, delete from $T$ the neighbors of $j$. The remaining
events are independent of the pair $(F_i,F_j)$, and the conditional
probability of avoiding the deleted events is at least $1-2D$
by the upper bound. Thus the term subtracted in the numerator
is at most $\sum_{j\in R}\Pr(F_i\cap F_j)/(1-2D)$.

Order the events and let $r_i$ be the hit probability conditional
on avoidance of the predecessors. The two estimates give
$\sum_i r_i=\Lambda+O(D\Lambda+\Delta)$ and
$\sum_i r_i^2\le4M\rho^2$. Expanding $\sum_i\log(1-r_i)$ now yields
\[
 \log\Pr(\text{no three-column hit})
 =-\Lambda+O(D\Lambda+\Delta+\rho\Lambda).
\]

We must also exclude hits using fewer columns without losing relative precision. For each $y_i$ a one-column hit requires that column to equal the direction of $y_i$. The chance of three selected scalars summing to the prescribed nonzero scalar is $O(k^3/p)$, by exposing ordered sample positions with repetition and conditioning on all but one distinct position. Its multiplicity is invertible for $p>3$. For two columns, if the doubled column cancels, only a single prescribed atom is needed on the remaining column, with probability $O(k/p)$. Otherwise the two net atoms form one of at most three pairs. For either orientation the required scalar sum on the doubled column has probability $O(k^2/p)$, and the other atom has probability $O(k/p)$. These exceptional tests each involve at most two columns, including the necessary single-atom test for cancellation. Conditioning on no three-column hit increases their individual probabilities by a factor at most $(1-4\ell p\rho)^{-1}$ by removing all events touching those columns and restoring them as above. Their total conditional probability is $o(1)$.

Summing the relative estimate over ordered distinct targets gives $\E(Z)_\ell=(1+o(1))\mu^\ell$ for falling factorials. The conclusions follow by the second moment, the factorial moment characterization of Poisson convergence, and Markov's inequality at $\lambda=0$.
\end{proof}

\paragraph{Context.}
Sharp thresholds for random additive bases have a substantial prior literature, for example \cite{G}. The specific input here is uniformity for scalar choices restricted to these columns. At $k=2,3,4$ the predicted limiting missing fractions are approximately $0.26360$, $0.01111$ and $0.00002331$. Each stays positive. These are statements about independent choices and do not exclude deliberately correlated assignments.

\begin{lemma}\label{energy}
In the same model,
\[
 \E E_3(A)/N=k^6+6k^3+o(1).
\]
For integer $k\to\infty$ in the stated range, $E_3(A)/(Nk^6)\to1$ in probability.
\end{lemma}
\begin{proof}
Let $X_y$ count successful unordered triples on distinct columns. For $y\ne0$ its mean is $k^3/6+O(k^3/\sqrt p)$, and the preceding joint bounds give
$\E X_y^2=(\E X_y)^2+\E X_y+O(\Delta+D\Lambda)$ using $\ell=1$. Indeed disjoint-column pairs factor exactly, and the product terms lost to adjacent pairs and the diagonal sum to at most $D\Lambda$. At zero every triple of distinct columns giving a relation lies in one coset of the cube roots of unity in $H$, as shown in Appendix~\ref{incproof} under \emph{Supports and codegrees} (see also \cite[Section 2]{IX}). Thus $X_0=O(h k^3)$ deterministically. Squaring and summing $6X_y$ gives the claimed main terms.

Let $V_y=r_A(y)-6X_y$. Deterministically $\sum_y V_y=O(h^2 k^3)$. A triple on at most two columns either uses one column, gives two nonzero net atoms, or cancels a pair. For nonzero $y$, the first two cases give $O(k^3)$ choices by the two-column bound. In the last case there are $O(kW)$ choices where $W$ counts columns containing some opposite pair of scalars. At zero use the crude $V_0=O(h k^3)$. Since $\E W=O(h k^2/p)$, we get
\[
 \E\sum_y V_y^2
 \ll h^2 k^6+h^2 k^3(k^3+k\E W)=O(p^5 k^6).
\]
Cauchy--Schwarz bounds the expected cross term by $O(p^{11/2}k^6)=o(N)$. For integer $k$, $|A|=kh$ identically. The nonnegative excess above $|A|^6/N$ is $o(Nk^6)$ in expectation for growing $k$. This proves the last assertion.
\end{proof}

\section{Repair without leaving the allowed columns}

There are two ways for a greedy repair to fail. It can exhaust the useful columns for a later target, or it can concentrate the new points on a set with large additive energy. We use one choice rule to control both effects. The column counts restart at each batch boundary, while the Fourier sums keep the contributions of all earlier batches.

The unrestricted repair bound of \cite{III} allows new points anywhere in $K$. Here we keep all points in $S$, with a local limit on the number added in each direction.

\subsection{A polynomial weight estimate}\label{monitor}
We give the form of the argument of \cite[Lemma 10]{IX}
needed when other objectives are monitored at the same time.
The estimate concerns any realized sequence of choices satisfying
a weight bound. In particular the rule may optimize a sum of
several potentials, and may restart some of them inside a batch.

Fix $0<\gamma<1/3$, put $\epsilon=1-3\gamma$, $n=h$,
$d=p/2$, and fix $C_0>0$. For a nonzero request $y$ use the
triple system $\mathcal T_y$ of independent supports with nonzero
coefficients. By Appendix~\ref{incproof}, its maximum degree is
at most $2d$, every pair has codegree at most two, and the sum
of absolute degree deviations from $d$ is $o(nd)$ uniformly in $y$.
Within a batch of at most $\lfloor\gamma n\rfloor$ requests
delete the three selected vertices permanently after each step.
Allow at most $\delta n$ additional vertices to be unavailable
for the current step alone, where
\[
 A_{\epsilon}=48/\epsilon^3+6/\epsilon,\qquad
 0\le\delta\le\epsilon^6\exp(-A_{\epsilon})/2304 .
\]
The systems and temporary exclusions may depend on past choices.

\medskip\noindent\textbf{Claim.}
Initialize the two weights per system and centre in step 3
at one at the beginning of a batch. If every weight is at most
$p^{C_0}$ through a prefix, then the list error defined below
is less than $\epsilon^3nd/2$ through that prefix for sufficiently
large $p$. At the next request within the batch at least
$\epsilon^3nd/12$ eligible triples remain after exclusions.
For $\delta=0$ the bound is $\epsilon^3nd/6$.
\begin{proof}
\medskip\noindent\emph{1. The list error.}
At step $i$ in a batch let $U$ be the unused set before applying the new temporary restrictions. Put $l=n-3i$, $b_i=d(l/n)^2$. For every system $F$ and every centre $x$, even a used one, let $q_{F,x}$ count pairs in $U$ completing $x$ to a triple of $F$. Monitor
\[
             E_i=\max_F\sum_x |q_{F,x}-b_i|.
\]
Until a first crossing of $\epsilon^3nd/2$, the requested system has $M\ge\epsilon^3nd/6$ unused triples by summing the current degrees over $U$. Temporary failures delete at most $2\delta nd$ of them. At least $\epsilon^3nd/12$ remain. Take the uniform trial on these remaining triples, for all the monitors used at this step.

\medskip\noindent\emph{2. The cost of conditioning.}
Let $\pi_z$ denote the resulting selection probability of $z\in U$. Without temporary failures the marginal vector is the current degree vector on $U$ divided by $M$. Its distance in sum of absolute values from the constant $3/l$ is at most $2E_i/M$ by the triangle inequality. Conditioning away a fraction $\alpha$ of triples changes the probability vector on triples by $2\alpha$ in that norm. The incidence matrix has column sums three. Hence
\[
 \sum_{z\in U}|\pi_z-3/l|
       \le\frac{12E_i}{\epsilon^3nd}+\frac{72\delta}{\epsilon^3},
 \qquad
 \max_z\pi_z\le\frac{24}{\epsilon^3 n}.
\]
Let $L_x$ be the decrease of $q_{F,x}$ after a triple is used, and $\mu_x$ its current trial mean. A pair disappears if either endpoint is used. Each marginal error contributes at most $4d$ times across centres, since a triple through an endpoint supplies two other centres. Double counting both endpoints costs at most six in total by the pair codegree bound. Thus for each $F$
\[
 \sum_x|\mu_x-6q_{F,x}/l|
 \le \frac{48 E_i}{\epsilon^3 n}+\frac{288\delta d}{\epsilon^3}+6.
\]

\medskip\noindent\emph{3. Closing the estimate.}
For each centre and system use two weights, initially one, with multipliers $1\pm\lambda(L_x-\mu_x)$ and $\lambda\asymp\sqrt{(\log n)/d}$. The trial mean multiplier is one. The bounds $0\le L_x\le6$ and $\mu_x\le4d\max_z\pi_z$ apply to the restricted trial. In a batch the drops telescope to at most $2d$ and the sum of means is $O_\epsilon(d)$. In detail, $|L_x-\mu_x|\le6$, so
\[
 \sum_{i<t}(L_x-\mu_x)^2
 \le 6\sum_{i<t}(L_x+\mu_x)
 \le 6(2d+96d/\epsilon^3).
\]
Here the step index on $L_x,\mu_x$ is suppressed. For large
$p$, $6\lambda\le1/2$, so both multipliers are positive. Provided all weights stay below $p^{C_0}$, taking logarithms and using $\log(1+u)\ge u-u^2$ for $|u|\le1/2$ gives absolute cumulative deviation $O_{\epsilon,C_0}(\sqrt{d\log n})$ at every prefix.

Indeed, for each of the two signs the logarithm of the
weight is at least
\[
 \pm\lambda\sum_{i<t}(L_x-\mu_x)
       -\lambda^2\sum_{i<t}(L_x-\mu_x)^2 .
\]
Its upper bound $C_0\log p$ gives the claimed two-sided
estimate after division by $\lambda$. No bound on the total
weight was used in this deduction.

To see the uniformity in the number of centres, put
$e_i(x)=q_{F,x}-b_i$ for a fixed system. Summing
$e_{i+1}(x)-e_i(x)$ first over time leaves a single signed
fluctuation $\sum_{i<t}(L_x-\mu_x)$ per centre. Take absolute
values only after this summation. The remaining one-step error,
apart from that fluctuation, is bounded in sum over centres by
\[
 \sum_x|\mu_x-6q_{F,x}/l|+(6/l)\sum_x|e_i(x)|+9d/n.
\]
Taking the maximum over systems does not sum their errors.
The weights bound all fluctuations simultaneously.

Now $b_i-b_{i+1}=6b_i/l-9d/n^2$. Sum the drift errors and the cumulative deviations at all centres, and use $l\ge\epsilon n$. Up to and including a proposed first crossing, for $t\le n$ we get
\[
 E_t\le o(nd)+288\delta nd/\epsilon^3
                   +(A_{\epsilon}/n)\sum_{i<t} E_i .
\]
The $o(nd)$ includes the initial errors, $O_{\epsilon,C_0}(n\sqrt{d\log n})$, $6n$ and $9d$. Denote the first two terms by $B$. Induction and the finite
geometric sum give $E_t\le B(1+A_\epsilon/n)^t\le Be^{A_\epsilon}$.
The induction needs the drift estimate only at times $i<t$,
when no crossing has occurred. The bound on $\delta$ makes its main term at most $\epsilon^3nd/8$, excluding the crossing.

\end{proof}

\subsection{Controlling energy while choosing the triples}
\begin{theorem}\label{rep}
Fix $0<\gamma<1/3$. For sufficiently large $p$ let $T\subset K^\times$ have $s$ elements. There exists $B\subset S$ with $T\subset 3B$, $|B|\le3s$,
\[
 \max_{x\in H}|B\cap\F_p^\times x|
 \le\left\lceil s/\lfloor\gamma h\rfloor\right\rceil,\qquad
 E_3(B)\ll_\gamma s^3+s^6/N .
\]
If $s\le\lfloor\gamma h\rfloor$ the chosen triples have pairwise disjoint supports. One deterministic rule, with no advance knowledge of $s$, achieves these estimates simultaneously at every prefix of length $s\le N$. More generally, the same estimates hold for an adaptive sequence of $s\le N$ nonzero requests with repetitions, with $T$ denoting the set of its distinct values and all bounds expressed in terms of the sequence length $s$. The energy bound holds for the resulting set. The fraction $1/3$ is the capacity limit for the specified use of three fresh columns per target.
\end{theorem}
\begin{proof}
We first prove the estimate with a known horizon. The case $s=0$ is immediate. For $s>0$ split the sequence into $J=\lceil s/\lfloor\gamma h\rfloor\rceil$ batches. Within a batch use the triple systems $\mathcal T_y$ of \cite[Section 10]{IX}. An edge specifies three independent columns and unique nonzero coefficients. Only edges avoiding all previously used columns of that batch are eligible. Reset the used set at batch boundaries. The hypothesis $s\le N$ gives $J\le N$ whenever the batch length is positive, including when the request sequence has repetitions. These rules imply the size and support bounds provided there is always a choice.

\paragraph{What must be maintained.}
Use Section~\ref{monitor} with $\delta=0$ and $C_0=24$.
The initial sum of the weights per batch is $W=2(N-1)h$.
Their expected updated sum in the uniform trial equals their
current sum. Both the known and unknown horizon constructions
below keep each weight at most $2N^2W<4p^{20}<p^{24}$.
The claim therefore gives at least $\epsilon^3hp/12$ eligible
edges, using $d=p/2$. We enforce the weight bound inductively,
so no assumption about future trials is required.

\paragraph{The uniform trial distribution.}
At step $i$ let $Z_i$ denote the indicator of the three atoms of a candidate edge, and $f_i$ its mean over eligible edges at this step. After the actual choice, $Z_i$ refers to the chosen indicator. The means throughout the proof are trial averages, even though the selection rule is deterministic. For a prescribed atom, its removal leaves at most three unordered two-column representations by the arithmetic input of Section 1. At each step before a possible first crossing we therefore have
\[
 0\le f_i\le C_\gamma p^{-3}\ind_S .
\]
We first record $E_3(S)\ll p^{12}$. On a nonzero target $z$ the ordered pair count is at most $6+p\ind_S(z)$, by separating distinct and coincident columns. At zero it is $|S|$. Summing this bound over the first atom in a triple gives
$r_S(y)\le7|S|+p(6+p)$ for $y\ne0$, because at most $6+p$ choices have $y-x\in S$. At zero we have $r_S(0)\le(6+p)|S|$. Squaring and summing proves the estimate.

For a function $f$ write $\widehat f(\chi)=\sum_z f(z)\overline{\chi(z)}$ over additive characters. Parseval gives $E_3(f)=N^{-1}\sum_\chi|\widehat f(\chi)|^6$, using the squared norm of the triple convolution for functions. For $F=\sum_i f_i$, nonnegative convolution and the preceding pointwise inequality imply
\[
 E_3(F)\le(C_\gamma s/p^3)^6 E_3(S)\ll_\gamma s^6/N .
\]
\paragraph{A second potential.}
For a character $\chi$ set $D_{i,\chi}=\widehat Z_i(\chi)-\widehat f_i(\chi)$. Each real or imaginary component of the next increment has trial mean zero and absolute value at most six. For $r\ge0$ let
\[
 P_r(v)=\E\big(v+6(\sigma_1+\cdots+\sigma_r)\big)^6
\]
with independent uniform signs. This polynomial is convex and $P_0(v)=v^6$. If $U$ is any such real increment, the chord between $v-6$ and $v+6$ gives
\[
 \E_{\rm trial}P_{r-1}(v+U)
 \le \tfrac12\{P_{r-1}(v-6)+P_{r-1}(v+6)\}=P_r(v).
\]
Write $V_{t,\chi}=\sum_{i\le t} D_{i,\chi}$. After $t$ choices use the potential
\[
 A_t=\frac1{2N P_s(0)}\sum_\chi
 \big(P_{s-t}(\operatorname{Re}V_{t,\chi})+P_{s-t}(\operatorname{Im}V_{t,\chi})\big).
\]
Here $A_0=1$ and $P_s(0)=6^6(15s^3-30s^2+16s)$ by counting the terms with even multiplicities. Thus $P_s(0)>0$ and is $O(s^3)$. Each trial step has average next potential at most the current potential.

\paragraph{One choice for both constraints.}
Initialize the weights of all $J$ batches in advance, leaving future batches at one and freezing completed ones. Add to $A_t$ the sum of all these weights divided by $JW$. The total starts at two. Choose an eligible edge minimizing the next total, with fixed tie breaking. The trial mean shows the total never increases. Every individual weight is therefore at most $2JW$ and $A_t\le2$. Inductively this is valid up to any proposed first crossing of the list-error threshold. The bound on the weights then excludes the crossing by Section~\ref{monitor}. This proves existence at every step without assuming the conclusion about the number of eligible edges.

Finally $|u+iv|^6\le4(u^6+v^6)$ gives
\[
 N^{-1}\sum_\chi |V_{s,\chi}|^6\le 16 P_s(0)=O(s^3).
\]
Adding back the trial means and using $|a+b|^6\le32(|a|^6+|b|^6)$ proves the asserted estimate for $\sum_i Z_i$. The indicator of its support is pointwise smaller, so monotonicity of nonnegative convolution proves the bound for $B$. The rule is an existence construction with finite comparisons. Exact algebraic arithmetic suffices for the character values and one can use dyadic steps for the list weights. No fast implementation is asserted.

\paragraph{One rule for all stopping times.}
Keep the same batches of \(\lfloor\gamma h\rfloor\) requests, preallocating \(J_*=\lceil N/\lfloor\gamma h\rfloor\rceil\) batches. Independently of those boundaries, divide time into intervals
\[
              [2^j,2^{j+1}-1],\qquad j=0,1,\ldots,
\]
with requests numbered from one. At the start of such an interval let \(W_j\) be the current total of all list weights, including future and frozen batches. Leave every individual weight and every used-column record in place. Restart only the Fourier potential with horizon \(m=2^j\) and zero cumulative error. Within this interval minimize at each step the sum of the new Fourier potential and the total list weight divided by the fixed \(W_j\). If the stream ends early no final step is required.

\emph{What happens at a boundary?} For example, with batches of length three, requests 1, 2 and 4 begin Fourier intervals. Request 2 retains the used columns from request 1. Request 4 begins both a new batch and a new Fourier interval. Request 7 starts a batch inside the interval $[4,7]$, so its Fourier total includes the errors from requests 4 through 6. This distinction is what allows a prefix bound at a time chosen after seeing the data.
The two trial inequalities hold conditionally at every actual history. Thus this sum starts at two and never exceeds two. In particular \(W_{j+1}\le 2W_j\), and anywhere in interval \(j\) every weight is at most \(2^{j+1}J_*W\le2NJ_*W\). This is still polynomial in \(h\). The first-crossing argument therefore applies to each whole batch, even if several Fourier restarts occur within it. Conversely a batch change does not restart the current Fourier potential. In particular no restart permits reuse of a column within its batch.

At a partial interval of length \(t\le m\), Jensen's inequality gives \(P_{m-t}(v)\ge v^6\). The same calculation as for a full interval bounds the sixth power of the normalized Fourier norm of its error by \(16P_m(0)=O(m^3)\). The triangle inequality for that norm now gives
\[
 \left(\frac1N\sum_\chi\left|\sum_{i\le s}D_{i,\chi}\right|^6\right)^{1/6}
    \ll \sum_{2^j\le s}2^{j/2}
    \le (2+\sqrt2)\sqrt{s}.
\]
The bound on the trial means uses the actual prefix length \(s\) directly. Adding the means back proves \(E_3(B_s)\ll_\gamma s^3+s^6/N\) for the set of atoms selected so far. All comparisons refer only to the present state. An adversary can therefore stop after observing any choice.
\end{proof}

\begin{corollary}\label{criterion}
Within the model of boundedly many atoms per column, existence along a sequence of primes of full threefold covers with $E_3=O(N)$ is equivalent to existence of sets of the same kind missing $O(p^2)$ targets with $E_3=O(N)$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{rep} to the nonzero omissions. It uses a bounded number of batches. If zero is missing, choose $x\in H$ and add $x,-2x$, since $x+x-2x=0$. These two extra atoms cost bounded energy. For any two sets
\[
 E_3(A\cup B)^{1/6}\le E_3(A)^{1/6}+E_3(B)^{1/6}
\]
by monotonicity for nonnegative convolution followed by Minkowski on the Fourier side. This proves the completion direction. The reverse is immediate.
\end{proof}

\begin{corollary}\label{construction}
For each fixed real $c>3$ and all sufficiently large primes there exists a threefold cover contained in $S$ with at most
\[
 k+1 \ \text{atoms per column},\qquad
 k=\left\lceil (24\log p+6\log c)^{1/3}\right\rceil ,
\]
and $E_3\le(16+o(1))N(\log N)^2$.
\end{corollary}
\begin{proof}
Take the random core with exactly $k$ atoms per column. The mean parameter in Theorem~\ref{random} is at most $p^2/c$. Its two factorial moment estimates give variance at most $O(p^2)+o(p^4)$. Choose $1/c<\gamma<1/3$. Since $\gamma h-p^2/c\gg_c p^2$, with probability tending to one the number of nonzero holes is at most $\lfloor\gamma h\rfloor$. Simultaneously Lemma~\ref{energy} gives core energy $(1+o(1))Nk^6$ with probability tending to one, choosing a sufficiently slowly decreasing error tolerance.

Use Theorem~\ref{rep} in one batch. The repair has energy $O(N)$ and uses at most one new atom per column. If zero is missing, choose an unused column with an existing core atom $a x$ and add $-2a x$. Such a column exists since at most $3\gamma h<h$ were used. The sixth-root inequality yields the claimed upper bound since $k^6\sim(24\log p)^2=16(\log N)^2$.
\end{proof}

The leading constant matches the growing-memory construction in \cite{V} in a different ambient group. The new restriction is that all points lie in $S$ and each column has a prescribed capacity. For fixed $k$, Theorem~\ref{random} leaves a positive fraction of the $p^6$ targets missing with high probability. Corollary~\ref{criterion} requires a missing fraction of order $p^{-4}$ or smaller. Bridging that gap with a uniformly bounded column size remains open.

\section{All time intervals and several orders at once}
A prefix estimate allows a short interval far into the stream to have unusually high energy. Restarting at the left endpoint would change the decisions already made. We give a single rule which forbids this concentration even if both endpoints are selected after the requests have been served.

For a nonnegative function on a finite abelian group of size $N$ put
\[
       E_r(F)=\sum_y(F^{*r}(y))^2,\qquad
       \|F\|_{[r]}=E_r(F)^{1/(2r)} .
\]
Fourier inversion identifies this norm with the normalized $L^{2r}$ norm of the Fourier transform. It is monotone on nonnegative functions by convolution. Write $Z_i$ for the counting measure of the three atoms used at time $i$, retaining multiplicities across time.

\begin{theorem}\label{interval}
Fix $R\ge3$ and $0<\gamma<1/3$. For all sufficiently large $p$ a deterministic online rule handles any stream of nonzero requests of arbitrary duration. Within each consecutive batch of $B=\lfloor\gamma h\rfloor$ requests, starting with the first, it uses three fresh columns per request. For every finite interval $I$ of $s\ge1$ consecutive requests, simultaneously for $2\le r\le R$,
\[
          E_r\Big(\sum_{i\in I} Z_i\Big)
            \ll_{\gamma,R} s^r+s^{2r}/N .
\]
The same estimate holds for the set of atoms used on $I$. Any interval meets at most $1+\lceil s/B\rceil$ batches. Freshness is imposed within each batch, with reuse permitted across boundaries.
\end{theorem}

Both orders of magnitude are necessary for the counting measure. The diagonal alone gives at least $(3s)^r$ by using the same ordered list of occurrences twice, and the total mass gives $(3s)^{2r}/N$ by Cauchy--Schwarz. For the support the lower bounds hold with its own size in place of $3s$.

\begin{proof}
\emph{1. The conditional input.}
Use the same uniform trial as in Theorem~\ref{rep} within one batch. Up to the first possible crossing of the list threshold there are $\gg_\gamma p^3$ choices. Thus its conditional mean $f$ satisfies $f\le C_\gamma p^{-3}\ind_S$ at every history considered. From the pair count used earlier we get
\[
 E_2(S)\le |S|^2+\sum_{y\ne0}(6+p\ind_S(y))^2\ll p^6 .
\]
Consequently $E_2(f)\ll_\gamma N^{-1}$. Since $\sum f=3$, the bound $|\widehat f|\le3$ gives $E_r(f)\le 3^{2r-4}E_2(f)$. Write $n_r=N^{1/r}$. For every order under consideration we have
\[
             \|f\|_{[r]}\le C/\sqrt{n_r},\qquad \|Z\|_{[r]}\le3,
\]
with $C$ uniform over the stream. Only these trial bounds, nonnegativity and polynomial control of the list weights are needed below.

\noindent\emph{2. The linear term is nonnegative.}
Group batches into epochs of $p$ whole batches, of length $P=pB$. For each interval contained in the epoch with prescribed length $m\le n_r$, start a separate monitor. Let $F$ denote the accumulated measure so far in that interval. For the next candidate $Z$, write
\[
 E_r(F+Z)=E_r(F)+L(F,Z)+Q,\qquad
 L(F,Z)=2r\sum_y F^{*r}(y)(F^{*(r-1)}*Z)(y)\ge0 .
\]
Fourier H\"older gives $L(F,Z)\le 2r\|F\|_{[r]}^{2r-1}\|Z\|_{[r]}$. Its trial mean is $L(F,f)$, so the mean gains a factor $O(1/\sqrt{n_r})$. For $Q$, expand both copies of the convolution. Each term with $j\ge2$ new factors is bounded in absolute value by $\|F\|_{[r]}^{2r-j}3^j$ by the same inequality. There are $\binom{2r}{j}$ such terms.

Stop this monitor immediately after the first crossing $E_r(F)>K^{2r}m^r$, where $K\ge1$ is a fixed large constant. Before each active update $\|F\|_{[r]}\le K\sqrt m$, so
\[
 0\le Q\le 4^{2r}(K\sqrt m)^{2r-2},\quad
 Y=\frac{L(F,Z)}{6r(K\sqrt m)^{2r-1}}\in[0,1],\quad
 \E_{\rm trial}Y\le C/\sqrt{n_r},
\]
enlarging $C$ if needed. Choose $K^2\ge 2\cdot4^{2R}$. Up to and including any crossing the total remainder is at most half the threshold. A crossing therefore requires
\[
                          \sum Y> K\sqrt m/(12r).
\]

\noindent\emph{3. An interval weight.}
Choose an integer $C$ as above and put $a=\lfloor\sqrt{n_r/m}\rfloor\ge1$. Begin at weight one and multiply at each active update by
\[
                         \frac{1+aY}{1+C/\sqrt m}.
\]
Freeze the weight outside the interval or after stopping. The conditional trial mean of this multiplier is at most one. Concavity gives $\log(1+aY)\ge Y\log(1+a)$. A crossing would therefore force the logarithm of the weight to exceed
\[
 \sqrt m\left(\frac{K}{12r}\log(1+a)-C\right)
       \ \ge\ \frac{K}{24r}\sqrt m\log(1+a),
\]
once $K\log2\ge24RC$. Since $\lfloor u\rfloor\ge u/2$ for $u\ge1$ and $(1+u/2)^2\ge1+u$, the last expression is at least
\[
 \frac{K}{48r}\sqrt m\log(1+\sqrt{n_r/m})
 \ \ge\ \frac{K}{48r}\log(1+\sqrt{n_r})
 \ \ge\ \frac{K}{16r^2}\log p .
\]
For the middle step $x\log(1+b/x)$ is increasing for $x>0$, by $\log(1+t)>t/(1+t)$. This uniform lower bound is what permits simultaneous control even of very short intervals.

\noindent\emph{4. One deterministic decision.}
Preallocate the monitors for all indicated intervals and orders in a single epoch. Add their weights to the column weights of Theorem~\ref{rep} for all $p$ batches, freezing the weights of inactive batches. The initial total is at most $2p(N-1)h+RP^2<p^{10}$ for large $p$. Choose $K>160R^2$ as well. At every step choose a candidate minimizing the updated total, resolving ties by a fixed order. Its trial mean is at most the current total. Hence every weight stays below $p^{10}$, precluding an interval crossing. This also excludes a first failure of the column invariant by Section~\ref{monitor} with $\delta=0$ and $C_0=10$: all trials up to that proposed failure started with the asserted menu bound. There is no conditioning on future requests. The comparison can use dyadic column steps and algebraic interval multipliers. The following reduction limits the number of active interval monitors.

\noindent\emph{5. Extending the stream.}
Restart the same rule in each epoch. Inside one epoch the bound holds for $m\le n_r$. For $m>n_r$ partition into at most $3m/n_r$ consecutive pieces of length at most $\lfloor n_r\rfloor$. The triangle inequality gives norm at most $3Km/\sqrt{n_r}$. Thus every within-epoch interval has norm $O_{\gamma,R}(\sqrt m+m/\sqrt{n_r})$. An arbitrary interval has at most two partial end epochs and at most $s/P$ full ones. The two ends contribute $O_{\gamma,R}(\sqrt s+s/\sqrt{n_r})$. For $r\ge2$, $n_r\le p^3\ll_\gamma P$, so the full epochs contribute $O_{\gamma,R}(s/\sqrt{n_r})$ as well.
Taking the $2r$-th power proves the result independently of the number of epochs.
\medskip\noindent\emph{6. A smaller implementation.}
For each order it suffices to track lengths $2^j\le n_r$ aligned at multiples of $2^j$ from the start of each epoch, truncating the last block at the epoch boundary. Use its nominal length in the weight. The crossing argument used only an upper bound on the number of updates. Thus only $O(R\log p)$ interval weights change per request, in addition to the column weights. For a window of length $m\le n_r$ inside an epoch take the largest $2^j\le m$. The window meets at most three of these blocks. Monotonicity and the triangle inequality give norm at most $3K\sqrt m$. Step 5 now applies with a different constant. This reduction counts weights, not the arithmetic needed to evaluate them.
\end{proof}

\paragraph{A consequence for diversity of sums.}
For any interval let $B_I$ be its atom support. Applying Cauchy--Schwarz to the $r$-fold count with multiplicity gives
\[
               |r B_I|\gg_{\gamma,R}\min(s^r,N).
\]
In particular one may choose the observation window after seeing the stream and still obtain a positive fraction of the ambient space at length comparable to $p^2$ for order three. The constant here gives no guarantee of a fraction tending to one.

\section{Temporary column failures during an adaptive stream}
A request can arrive together with a list of columns that are unavailable just for that request. These lists may be chosen after observing every previous decision. Treating the union of past lists as permanently unavailable would quickly exhaust the system.

\begin{theorem}\label{locks}
Fix $0<\gamma<1/3$ and $R\ge3$. There exists $\delta>0$ such that all conclusions of Theorem~\ref{interval} hold even when at most $\delta h$ columns are forbidden at each step. The current request and forbidden set are revealed before the choice. Already used columns remain unavailable for the rest of the batch. With $\epsilon=1-3\gamma$, one sufficient value is
\[
    A_{\epsilon}=48/\epsilon^3+6/\epsilon,\qquad
    \delta=\epsilon^6\exp(-A_{\epsilon})/2304 .
\]
This sufficient asymptotic tolerance is very small. For example,
$\gamma=0.3$ gives $A_{\epsilon}=48060$ and $\log\delta<-48081$.
Even one temporary failure under this bound would require
$h\ge1/\delta$. The finite experiments below use separate
certificates and do not demonstrate this asymptotic guarantee.
\end{theorem}
\begin{proof}
Apply the polynomial weight estimate in
Section~\ref{monitor} with $C_0=10$ and the displayed $\delta$.
It gives at least $\epsilon^3nd/12$ choices after the restriction,
where $n=h$ and $d=p/2$, provided the weights stay below $p^{10}$.
We now enforce this condition at the same time as the interval bounds.

\noindent\emph{Simultaneous selection.}
The new menu still has $\gg_\gamma p^3$ choices. A prescribed atom participates in at most three by the residual-pair bound. Thus the conditional mean of the new counting measure still satisfies the pointwise estimate used in step 1 of Theorem~\ref{interval}. Use the interval weights with the enlarged constant $C$, and minimize the combined updated total exactly as there. Their trial inequalities use the same restricted trial as the two centre weights. The total starts below $p^{10}$ and never increases, giving the weight bound required by the estimate. This induction uses only trials before a proposed first failure. Epoch and batch restarts are unchanged.
\end{proof}

A persistent forbidden set of size $\lfloor\delta h\rfloor$ leaves exactly $h-\lfloor\delta h\rfloor$ columns, so the three-fresh-column rule requires $3\lfloor\gamma h\rfloor\le h-\lfloor\delta h\rfloor$. Determining the best tradeoff between temporary failure rate and batch length remains open.

\section{Direction loads on rolling intervals}\label{rollingports}
Write $D_x=\F_p^\times x$ for the class of directions indexed by
$x\in H$. A port at vertex $u$ serves all outgoing edges
$(u,u+a)$ with $a\in D_x$. Count traversals summed over those edges
at a single vertex. Requests may repeat. Each request $y$ asks
every vertex $u$ to send one unit to $u+y$.

\begin{corollary}[Sliding intervals of disjoint ports]\label{rolling}
Under the hypotheses of Theorem~\ref{locks}, retain $B$ from
Theorem~\ref{interval} and put
\[
 w=1+\lfloor\delta h/6\rfloor .
\]
An online rule tolerates up to $\lfloor\delta h/2\rfloor$ externally
forbidden classes per request. Every interval of $w$ requests uses
pairwise disjoint classes. On every interval of length $s\ge1$,
each port and each directed edge has load at most
\[
 \min\{\lceil s/w\rceil,\ 1+\lceil s/B\rceil\}.
\]
For the vector $L_I(a)$ of loads per directed edge indexed by
direction, extended by zero outside $S$, one simultaneously has
$E_r(L_I)\ll_{\gamma,R}s^r+s^{2r}/N$ for $2\le r\le R$.
\end{corollary}
\begin{proof}
At each decision add to the external failures the classes used
in the preceding $w-1$ requests, or in all preceding requests
if there are fewer. There are at most
$\lfloor\delta h/2\rfloor+3\lfloor\delta h/6\rfloor\le\delta h$
forbidden classes. They are known before choosing the word, so
Theorem~\ref{locks} applies. Two occurrences of a class have indices
at least $w$ apart, and no word repeats a class.

Consider the $j$th letter $a$ of a chosen word. If its preceding
letters sum to $v$, then that step leaves $u+v$ as $u$ runs over
the group. Translation is bijective, so the step uses each directed
edge of direction $a$ exactly once. Consequently
\[
 L_I=\sum_{i\in I}Z_i,\qquad
 \text{load of port }x\text{ at any vertex}=\sum_{a\in D_x}L_I(a).
\]
Partition the interval into $\lceil s/w\rceil$ consecutive pieces
of length at most $w$ to get the first bound. Intersect it instead
with the fixed batches to get the second. The energy claim follows
from the displayed identity and Theorem~\ref{interval}.
\end{proof}

For $w\ge3$, if admitted directions stay available for all three hops
of the request, one request may start per time step. At most three
successive requests are then active. Their classes are disjoint,
and for each active hop every vertex sends once in its assigned
direction. This scheduling observation assumes distinct ports can
transmit simultaneously. The load bound itself concerns admitted
words, with failures specified at admission. The value of $\delta$
above gives a very small fraction, so the window guarantee can be
trivial at the field sizes in the next section.

\section{Finite tests of selection and covering}
\paragraph{Stopping inside an interval.}
The separate test \texttt{prefix\_test.py} uses six target systems at \(p=5\), batches of three and a stream of twelve requests. The Fourier potential restarts at requests \(1,2,4,8\) and the batches at \(1,4,7,10\). At each step the request selects a system with the largest remaining menu, with ties broken by index. This exercises the overlapping restarts on one play. It gives no worst-case length for this small field.

The script evaluates the trial inequalities exactly. For a real signed error measure \(e\), put \(e^\vee(x)=e(-x)\). The Fourier transforms of \((e+e^\vee)/2\) and \((e-e^\vee)/2\) are the real part and \(i\) times the imaginary part of \(\widehat e\), respectively. Their even absolute moments of order \(2j\) are squared norms of \(j\)-fold convolutions by Parseval. All needed moments therefore use rational arithmetic. The program verifies the total potential inequality on every trial menu and the coverage of every prefix.

\paragraph{Independent scalar choices and greedy completion.}
Each column received a seeded permutation of the $p-1$ available scalars. We inserted the first four in each column. While holes remained we considered an unused fifth scalar on each still eligible column, trying all values. The score of a candidate $z$ is $|\{y\text{ missing}: y-z\in A+A\}|$. We inserted a maximum-score candidate, updated every triple including repetitions, and repeated. This greedy rule is distinct from the triple repair in Theorem~\ref{rep}. It has no general success guarantee.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$p$ & $h$ & Holes at 3 & Holes at 4 & Added & Final size & $E_3/N$\\
\midrule
5 &21&960&0&0&84&1934.85\\
7 &43&5162&156&30&202&5624.35\\
11&111&52532&433&31&475&4092.28\\
13&157&129112&997&48&676&4534.98\\
17&273&539458&3074&93&1185&5197.75\\
19&343&990319&5202&124&1496&5523.85\\
\bottomrule
\end{tabular}
\end{center}
All six final sets cover the entire group including zero. The table consists of selected examples. At seven the initial seed stalled before full coverage and a different seed was used for the displayed certificate. No success rate is inferred. At five the four-scalar core is already all of $S$.

\paragraph{A finite-size comparison.}
For integer $k$ the number of unordered choices using three different
columns, averaged over all targets by division by $p^6$, is exactly
$\binom h3 k^3/p^6$. Retaining the leading cubic term in $h$ and
using a Poisson approximation suggests the benchmark
\[
 b_k(p)=\exp\left\{-\frac{k^3}{6}
                    (1-1/p+1/p^2)^3\right\}.
\]
The table compares it with the observed fractions of all targets
missed before repair. The benchmark neglects repetitions and
dependence. Theorem~\ref{random} concerns nonzero targets in the
limit and supplies no finite error estimate for these selected runs.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & Observed, $k=3$ & $b_3(p)$ & Observed, $k=4$ & $b_4(p)$\\
\midrule
5 & $6.144\cdot10^{-2}$ & $6.945\cdot10^{-2}$ & 0 & $1.796\cdot10^{-3}$\\
7 & $4.388\cdot10^{-2}$ & $4.778\cdot10^{-2}$ & $1.326\cdot10^{-3}$ & $7.403\cdot10^{-4}$\\
11 & $2.965\cdot10^{-2}$ & $3.099\cdot10^{-2}$ & $2.444\cdot10^{-4}$ & $2.653\cdot10^{-4}$\\
13 & $2.675\cdot10^{-2}$ & $2.711\cdot10^{-2}$ & $2.066\cdot10^{-4}$ & $1.932\cdot10^{-4}$\\
17 & $2.235\cdot10^{-2}$ & $2.252\cdot10^{-2}$ & $1.274\cdot10^{-4}$ & $1.245\cdot10^{-4}$\\
19 & $2.105\cdot10^{-2}$ & $2.107\cdot10^{-2}$ & $1.106\cdot10^{-4}$ & $1.063\cdot10^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
At $p=19$ the four-scalar prediction is close to the observed
fraction. At $p=7$ the observation is almost twice the benchmark.
At $p=5$ there is no randomness in the four-scalar choice.

\paragraph{Reproduction.}
The accompanying \texttt{sparse.cpp} enumerates unordered triples when their last atom is inserted. The weights for three equal, exactly two equal and three distinct atoms are $1,3,6$. At each stage it checks total representation mass $|A|^3$ and records the sum of the squared integer counts. A separate \texttt{verify.py} reconstructs the stored labels and checks the four-scalar and final counts by rounded six-dimensional cyclic Fourier convolution. The exact enumeration supplies the finite certificates. The numerical convolution is a second check. These finite covers and the logarithmic bound do not settle Erd\H os problem 1192.

\section{Offline congestion after direction failures}\label{traffic}
We now give the optimizer the entire demand set and charge each
individual direction separately. The failure set is fixed across
that demand. In Sections 8--12, $h$ is a hop bound, $S$ is the set of
directions before failure, and $A$ is its surviving subset.
The cyclic certificates at the end concern this offline problem.

Let $G$ be finite abelian, written additively, and $S\subseteq G\setminus\{0\}$ a set of directions. Each $x$ has one directed edge to $x+s$ for each $s\in S$. An outage deletes every edge of each failed direction. Denote the surviving set by $A$. Every vertex sends one unit to $x+t$ for each $t$ in a common set $T\subseteq G\setminus\{0\}$. Fix a hop budget $h$. A route word for $t$ lists at most $h$ members of $A$, possibly repeated, summing to $t$. We choose one word per offset and translate it to every source. Routes may be recomputed after observing the outage.

The degree--diameter problem \cite{DF} asks about reaching all vertices. Forwarding indices \cite{Xu} measure congestion. Here the demand is prescribed and only the translated routing rule is optimized. Our earlier timetable problem \cite{Time} fixes unaffected transmissions. We allow all words to change, and charge total traversals per directed edge over the entire traffic matrix. This does not impose time slots, queue bounds or delivery deadlines.

Let $\mathcal W_t$ contain the admissible words, identifying permutations since their sums and loads agree. Assume each set is nonempty. Write $a_s(w)$ for the multiplicity of $s$ in $w$. For each occurrence of $s$, translation of the preceding partial sum permutes the sources. Thus each surviving edge in direction $s$ sees exactly
\[
 \ell_s=\sum_{t\in T}a_s(w_t)
\]
traversals. Minimize $\max_s\ell_s$ and denote the optimum by $L_{\rm tr}$. A word containing a zero-sum subword may be shortened by deletion without increasing any load.

\section{Unused capacity has a prescribed sum}
For an integer budget $C\ge0$ and prices $\pi_s\ge0$, define
\[
 d_\pi(t)=\min_{w\in\mathcal W_t}\sum_s \pi_s a_s(w),\quad
 R_\pi=C\sum_s \pi_s-\sum_t d_\pi(t),\quad
 g_C=C\sum_{s\in A}s-\sum_{t\in T}t.
\]
The first two quantities are real. The last belongs to $G$.
\begin{theorem}\label{res}
If $L_{\rm tr}\le C$, there is a single integer vector $0\le z_s\le C$ satisfying
\[
 \sum_{s\in A}z_ss=g_C,\qquad
 \sum_{s\in A}\pi_s z_s\le R_\pi\quad\text{for every }\pi\ge0.
\]
In particular with unit prices, $g_C$ must be reachable in at most $R_{\bf1}$ steps. If $R_{\bf1}=0$ then $g_C=0$.
\end{theorem}
\begin{proof}
Take $z_s=C-\ell_s$. Summing the routing equations in $G$ gives the equality. Pricing every traversal and using the separate minimum for each offset gives the inequalities.
\end{proof}
For integer prices this is a small exact test when $R_\pi$ is small. Starting with cost zero at the identity, process directions one at a time. For direction $s$ replace the cost at $x$ by the minimum of the preceding costs at $x-js$ plus $j\pi_s$, over $0\le j\le C$, assigning infinity to unavailable states. The final cost at $g_C$ must be at most $R_\pi$. Dropping the coordinate caps gives an even simpler necessary test. A successful test alone need not decompose the proposed loads into routes.

\section{Fractional comparison and rounding}
Allow a probability distribution $x_{tw}$ on each $\mathcal W_t$. Let $L_*$ be the minimum of the maximum expected direction load. Averaging any fractional edge routing over all translations preserves feasibility and cannot increase its maximum load. The translated fractional optimum is therefore also the unrestricted fractional optimum. Finite minimax applied to the direction player and the word choices yields
\[
 L_*=\max_{\substack{\pi\ge0\\\sum_s \pi_s=1}}\ \sum_{t\in T} d_\pi(t).
\]
For fixed prices the minimum separates over offsets. This explains why a price vector gives a lower certificate for every routing, whereas the congruence in Theorem~\ref{res} uses the common-word rule.

\subsection{What the price test recognizes}
There is a stronger version of Theorem~\ref{res} which is useful when the slack is small. Allow prices of either sign, keeping the finite hop budget. Write $a(w)$ for the multiplicity vector of a word. The possible fractional load vectors form the compact convex set
\[
 \mathcal P=\sum_{t\in T}\operatorname{conv}\{a(w):w\in\mathcal W_t\}.
\]
For any candidate integer vector $z$ with $0\le z_s\le C$, put $v=C\mathbf1-z$. Then
\begin{equation}\label{price}
 v\in\mathcal P\quad\Longleftrightarrow\quad
 \pi\cdot z\le R_\pi\ \text{ for every }\pi\in\mathbb R^A.
\end{equation}
Indeed the minimum of $\pi\cdot v'$ over $v'\in\mathcal P$ is the sum of the separate minima. A point outside the polytope is strictly separated by a linear functional, with its sign chosen to put the point below the minimum. This proves both implications. Negative prices cause no unboundedness since the word list is finite. In particular one must keep words containing cycles when using the signed version for exact loads.

Consequently one can enumerate nonnegative integer slack vectors with total at most $R_{\bf1}$ and coordinate cap $C$, discard those with the wrong group sum, and solve a fractional feasibility problem with load \emph{equal} to $v$ for each survivor. For $R_{\bf1}\ge0$ the number of these problems is at most
$\binom{|A|+R_{\bf1}}{R_{\bf1}}$ by stars and bars. For fixed slack this is polynomial in the direction count. If every candidate is discarded or infeasible, the integer cap fails. If a candidate survives, one must still decide whether the integral vector in this Minkowski sum can be assembled from one actual word per offset. The following rounding lemma bounds the extra capacity needed without such a decomposition.

\begin{lemma}\label{round}
For nonempty traffic, $L_{\rm tr}\le\lceil L_*\rceil+h-1$.
\end{lemma}
\begin{proof}
We include the iterative relaxation argument, related to bounded-degree matroid rounding \cite{KLS}, to handle repeated occurrences in one word. Impose the integer cap $C=\lceil L_*\rceil$ on every direction. Keep one probability-simplex equation per unresolved offset. Take a vertex of the current feasible polytope. Delete options of weight zero. Fix any option of weight one, remove its group and subtract the corresponding multiplicities from the remaining caps. Repeat on the smaller polytope. These operations preserve feasibility.

When all remaining variables are strictly fractional, let $n_{\rm var}$ be their number and $k$ the number of groups. At least $n_{\rm var}-k$ independent tight direction rows are needed in addition to the $k$ equations. For an active row put
$u_s=\sum_{t,w}a_s(w)(1-x_{tw})$ on the remaining options. Over all active rows the sum is at most $h(n_{\rm var}-k)$. There must be an active row with $u_s<h$. Otherwise equality holds, there are exactly $n_{\rm var}-k$ active rows and each remaining option has total active multiplicity $h$. The sum of the active rows would then equal $h$ times the sum of the group rows, contradicting full rank.

Drop such a row. Whatever the later choices among the remaining options, its additional load above the current fractional load is at most $u_s<h$. The eventual load and the original cap are integers, giving the claimed excess. Each iteration removes a variable, group or constraint. This proves termination.
\end{proof}

\begin{theorem}\label{two}
There are arbitrarily large two-hop instances with $L_*=1$ and $L_{\rm tr}=2$.
\end{theorem}
\begin{proof}
Take $H=\mathbb F_2^d$ for $d\ge2$, $G=H\oplus\langle e\rangle$ with $e$ of order two, and $A=e+H$. Choose $|H|/2$ nonzero offsets in $H$ whose sum is nonzero. Such a set exists by starting with any subset of that size and, if necessary, exchanging one point with an unused nonzero point. Every route needs two steps. For each $t$ use the uniform distribution on pairs $(s,s+t)$ for $s\in A$. Both positions are uniform, giving load one. The work lower bound gives equality.

At cap one there is no slack, and $\sum_{s\in A}s=0$ since $d\ge2$. The nonzero sum of the offsets violates Theorem~\ref{res}. Lemma~\ref{round} gives the upper bound two.
\end{proof}
At cap one the problem in Theorem~\ref{two} is exactly a perfect matching of $H$ with prescribed differences. Removing $e$ from the two directions of each route gives a pair of elements of $H$, and capacity one uses every element once. The sum obstruction is the necessary side of the Balister--Gy\H ori--Schelp problem \cite{BGS}. The converse in that matching problem is unnecessary here. Our finite tests below instead concern spare capacity, a restricted direction set and three hops.

This obstruction applies to translation-invariant integral templates. A routing that chooses a separate word at each source has additional freedom.

\section{Constructing spare directions}
Write $M=|G|$. The following design lemma starts with an arbitrary set $B$ of size $b$ and a representation of each requested offset as an ordered sum of exactly $h$ elements of $B$. Zero and repetitions are allowed at this stage. The final routes use distinct nonzero directions.

\begin{theorem}\label{layers}
Let $h\ge3$, $f\ge0$ and $k=h(f+1)$. Suppose
\[
 kb+\binom{k}{2}b^2<M .
\]
There is a set of $kb$ directions, partitioned into $f+1$ disjoint layers, each serving all of $T$ in $h$ hops. If $b_{tj}$ is the chosen entry for offset $t$ in slot $j$, then after any $f$ direction failures the translated load can be bounded by
\[
 \max_{j,b'\in B}|\{t\in T:b_{tj}=b'\}|.
\]
Here $j$ ranges over the $h$ slots. The direction set has $h$-fold ordered energy at most $k^{2h} E_h(B)$.
\end{theorem}
\begin{proof}
In each layer choose independent uniform shifts for its first $h-1$ slots, and use the negative sum for its last shift. Use independent layers. Each shift is uniform, and two shifts are independent even within a layer, since the constraint leaves at least one other free slot when two are prescribed. The probability that some translated copy contains zero is at most $kb/M$. The probability that two distinct copies intersect is at most $\binom{k}{2}b^2/M$ by pairwise independence. Choose an outcome avoiding both events.

Replace each slot entry by its translate. The shifts cancel in each word and all slots use disjoint sets of directions. At least one entire layer survives. In that layer each direction carries exactly the multiplicity of its entry in its slot. For energy, $E_h(B)$ counts equal pairs of ordered $h$-sums. Its $2h$th root is the normalized Fourier $L^{2h}$ norm of the unnormalized transform of the indicator, by orthogonality. Translations preserve that norm, and the disjoint union adds the indicators. Apply the triangle inequality.
\end{proof}

\begin{corollary}\label{design}
For fixed integers $h\ge3$ and $f\ge0$ and $n=M^{1/h}$ sufficiently large, any list of $1\le t\le n\log n$ distinct nonzero offsets admits the preceding fault-tolerant design of degree
\[
 O_{h,f}\left(t\log(2+n\log n/t)/\log n\right).
\]
The order is best possible for worst-case traffic even without failures.
\end{corollary}
\begin{proof}
For the size comparison, Okechukwu \cite[Theorem~1.2]{Oke}
obtains the sharp worst-case leading constant for the common
basis problem when $v=\log(n\log M/t)\to\infty$ and
$v=o(\log M)$. The size there is asymptotic to
$h^2tv/((h-1)\log M)$. That constant concerns the basis before
the fault-tolerant layers are formed. We claim only the order
of the degree after adding them.

The supplement includes the proof of the prescribed-set estimate
as \texttt{BasisEstimate.pdf}. This is the only application of that
estimate here. By \cite[Theorem~1]{SB}, we may choose $B$ with the indicated size, which is $O_h(n)$. Hence the left side of the size condition of Theorem~\ref{layers} is $O_{h,f}(n^2)=o(M)$. For the converse choose a hard $t$-set from \cite[Theorem~1]{SB}.
If it contains zero, replace zero by an unused nonzero offset,
possible since $t<M-1$ for large $M$. Given directions serving
the resulting traffic, adjoin zero and pad every route to length
$h$. The original hard set is now covered, since zero itself
uses only padding. Thus the direction count plus one satisfies
the basis lower bound. Nonempty traffic needs at least one
direction, so adjoining zero at most doubles that count.
\end{proof}

\paragraph{Enforcing a load cap.}
For any $1\le L\le t$, partition the traffic into groups of at most $L$ offsets. Give each group its own layers. Write $b_i$ for the basis sizes. The same union bound works simultaneously if $k\sum b_i+(k\sum b_i)^2<M$. Distinct groups then have disjoint direction sets and maximum load at most $L$. Taking groups of size $L$ except for the last gives degree $O_{h,f}(t\log(2+n\log n/L)/\log n)$ by monotonicity of the size formula. Even $O_{h,f}(t)$ directions satisfy the size condition asymptotically. At $L=1$ the degree is of order $t$, optimal up to constants since every offset needs at least one edge. Strong connectivity outside the prescribed demands is a separate requirement. It holds if the demands generate $G$, since in a finite group the nonnegative semigroup generated by the demands then equals $G$.

\paragraph{Why energy alone cannot certify load.}
Let $G=\mathbb Z/2\oplus\mathbb Z/4^b$, with $b\ge2$, and take $g=(1,0)$ and $s_i=(0,4^i)$ for $0\le i<b$. All triple sums of these generators determine the multiset uniquely by base-four digits of the second coordinate, including the number of copies of $g$ by subtraction from three. Thus $E_3\le6(b+1)^3$. Yet every one of the $b$ offsets $g+s_i$ requires direction $g$, giving load at least $b$ and total loss of this traffic if $g$ fails. The small-basis size question \cite{ABS} and the route allocation question require different information.

\section{Exact three-hop certificates}\label{portcert}
We used cyclic groups with the direction sets in the supplementary data. The offsets are all nonzero elements reachable in three or fewer hops after \emph{each} single failure, with words chosen separately for each outage. They are fixed throughout each row. We enumerated multisets of length one through three and optimized over a binary choice for each word. The proof of optimality uses only the exported words and integer arithmetic.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$|G|$ & $|S|$ & $|T|$ & Intact & One failure & Cases checked\\\midrule
101&11&84&18&20&12\\
211&14&170&29&32--33&15\\
401&18&318&45&48&19\\
\bottomrule
\end{tabular}
\end{center}
For 40 cases the stored nonnegative integer prices give $\sum_t d_\pi(t)>(L-1)\sum_s \pi_s$ for the exhibited load $L$. The remaining six all occur at order 211. In the order used by the data file, the intact set is
\[
 (50,176,146,140,188,10,28,120,187,97,128,2,12,92).
\]
With the indicated direction removed, cap 32 fails as follows.
\begin{center}
\begin{tabular}{rrrrrrr}
\toprule
Failed direction&146&188&10&28&120&97\\
\midrule
$R_{\mathbf 1}$&1&2&0&0&1&1\\
$g_{32}$&117&39&38&95&105&208\\
\bottomrule
\end{tabular}
\end{center}
For example, after losing 188, none of the surviving directions, their pair sums with repetitions, or zero is 39 modulo 211. The other five exclusions need only zero or a single step. Theorem~\ref{res} therefore forces load at least 33 and the recorded words attain it. The verifier recomputes the workload separately for each group and checks every word. Commutativity permits one canonical order per multiset. These are finite optima for fixed directions and traffic, with no claim of best topology.

\section{Comparing online and offline port loads}
Return to the column model of Section~\ref{colsetup} and the
port loads of Section~\ref{rollingports}. Write $h=p^2-p+1$,
$N=p^6$ and $S=\F_p^\times H$. In this section the hop budget
is three. A port aggregates the directions in a single column.
For each request $y$ every vertex $u$ sends one unit
to $u+y$. A failed class is unavailable at every vertex for that
request. Compare the policies on the same realized sequence of
offsets and failed classes. The freshness rule within batches is
a restriction on the online policy only.
The offline policy knows the entire stream and can split each
unit of traffic among paths of length at most three. Let $P_*$ be
its minimum possible maximum total outgoing load at any vertex
and port over the stream. Let $P_{\rm on}$ denote the corresponding
load of the online rule of Theorem~\ref{locks}, starting with a
fresh batch.
The port load is cumulative over requests. Paths use the
classes available at their request, with no transit deadlines.
The offline benchmark may choose different paths at different
sources. It need not translate a common word.

\begin{corollary}[A fractional benchmark]\label{compare}
Fix $0<\gamma<1/3$ and use the failure allowance of
Theorem~\ref{locks} for sufficiently large $p$. Put
$U=K\setminus(\{0\}\cup S\cup(S+S))$.
Then $|U|\ge(1/2-o(1))N$. For every stream of $s\ge1$ offsets
in $U$, repetitions allowed, one has
\[
 \frac{3s}{h}\le P_*\le P_{\rm on}\le
 \left\lceil\frac{s}{\lfloor\gamma h\rfloor}\right\rceil .
\]
In particular for every $\eta>0$ one can fix $\gamma$ and a
positive failure tolerance so that $P_{\rm on}\le(1+\eta)P_*$
for all sufficiently large $p$ and sufficiently large $s/h$.
For a stream listing every nonzero offset once in any order,
the analogous ratio bound is $6/5+\eta$.
\end{corollary}
\begin{proof}
Let $a=|S|=(p-1)h$. Unordered pairs with repetition give
$|S+S|\le\binom{a+1}{2}$. Thus $|U|\ge N-1-a-\binom{a+1}{2}$,
which gives the asserted density since $a/p^3\to1$.

More generally, divide the requests into counts $s_1,s_2,s_3$
according as the nonzero offset belongs to $S$, to $(S+S)\setminus
S$, or to $U$. If $f_{i,u,P}$ is the offline flow on path $P$
from source $u$ at request $i$, then $\sum_P f_{i,u,P}=1$.
Summing all port loads and counting each hop once gives
\[
 Nh P_* \ \ge\ \sum_{i,u,P}|P|f_{i,u,P}
       \ \ge\ N(s_1+2s_2+3s_3)
\]
for an optimal flow. Failed classes can only increase the minimum
path length. Feasibility follows from Theorem~\ref{locks} because
its three nonzero summands give a feasible translated path.
In particular $P_*\le P_{\rm on}$ even if the failures were
chosen in response to past online decisions.

For offsets in $U$ the last count gives $3s/h$. For the online
upper bound, the map from a source to the vertex reached before
a specified hop is a translation, hence bijective. Its class
therefore charges every vertex exactly once. No other hop in
that batch uses this class. The possible partial last batch
accounts for the ceiling.

The resulting ratio is at most
\[
 \frac{h}{3\lfloor\gamma h\rfloor}+\frac{h}{3s}.
\]
For instance, fix $\gamma=1/[3(1+\eta/4)]$ and then fix
$\delta$ as in Theorem~\ref{locks}. The first term tends to
$1+\eta/4$ and is at most $1+\eta/2$ for large $p$.
The second is at most $\eta/2$ once $s/h\ge2/(3\eta)$. The energy conclusions of
Theorem~\ref{locks} still apply to these choices.

For the full stream, at most $a$ offsets have a one-hop route
and at most $\binom{a+1}{2}$ admit a two-hop route. A lower bound
on the total path length per source is consequently
\[
 3(N-1)-2a-\binom{a+1}{2}=(5/2-o(1))N.
\]
This may count some savings twice, which only weakens the bound.
Divide by $h$ and compare with the same batch upper bound at
$s=N-1$. For fixed $\gamma$ the limiting upper bound on the
ratio is $2/(5\gamma)$, which tends to $6/5$ as $\gamma$ increases
to $1/3$. With the preceding choice its value is
$6/5+3\eta/10$, leaving room for rounding and the vanishing errors.
\end{proof}
The tolerance depends on $\gamma$ and hence on the chosen accuracy.
These comparisons concern port loads. A separate edge for every
scalar in a column gives a different optimization problem.

\paragraph{A finite certificate for the benchmark.}
At $p=7$ index the columns by the powers $x_j$ of the generator
of $H$ used in the accompanying column data, with indices modulo
$43$. For $0\le i<43$ take the offset
$x_{3i}+x_{3i+1}+x_{3i+2}$ and forbid class $3i+3$.
The supplied check enumerates $S+S$ and verifies that all
$43$ distinct offsets lie in $U$. In batches of fourteen
requests the displayed words use disjoint classes, since a
batch uses at most $42$ consecutive indices. Across all
requests the indices run through three full cycles. Thus every
port has load three, attaining the fractional lower bound even
with those failures. This finite schedule illustrates the
benchmark. It does not require the asymptotic failure tolerance
to allow even one failed class at $p=7$.

\paragraph{The matching optimization problem.}
For request $i$, let $W_i$ consist of the admissible words for
its offset after its class exclusions, and let $a_x(w)$ count
occurrences of class $x$ in $w$. The fractional comparison
earlier in the paper gives, with prices on ports,
\[
 P_*=\max_{\pi\ge0,\ \sum_x\pi_x=1}
          \sum_i\min_{w\in W_i}\sum_x\pi_x a_x(w).
\]
Indeed average any feasible flow over all translations. This
preserves each request and its exclusions, and cannot increase
peak load. The resulting distribution on words is the same at
every source for a given request. Each word contributes its
class counts at every vertex by translation. Conversely any such
distributions define a feasible flow. Finite minimax now gives
the formula, with separate minimization for each request. The
uniform price recovers the hop lower bound used above. This
argument would require modification for vertex-specific failures.

\appendix
\section{Incidence estimates for the column family}\label{incproof}
We give the derivation from \cite[Sections 2--7 and 10]{IX}
in the notation used here. Each vertex is a projective column
represented by $x\in H$. An atom is $cx$ with $c\in\F_p^\times$.
First count unordered representations on three distinct columns
\emph{with} coefficients. Write $A_x(y)$ for their number through
$x$. Only later do we pass to linearly independent supports.
Throughout $y\ne0$.

\paragraph{A matrix test.}
Number rows and columns modulo three. Put $M=sI+Y$ where the
diagonal of $Y$ is zero and its entries in positions
$01,21,20,10,12,02$ are $y,y^p,\ldots,y^{p^5}$, in that order.
Let $J$ shift indices forward by one. The map
$\Phi(M)=J(M^{(p)})\tr J^{-1}$ fixes precisely these matrices
among equal-diagonal matrices when $s\in\F_p$ and $y\in K$.
The fixed rank-one matrices of diagonal one are
$P(x)=u b\tr$ with $u=(1,x^{-1},x^{p-1})\tr$, $b_i=1/u_i$.
Indeed entry $01$ determines the others, and the identities at
$01,12,02$ force $x^{1+p^4}=x^{p^5}$, equivalently $x^h=1$
using $p^3$-inversion from $01,10$.
Conversely $p^2\equiv p-1$ and $p^3\equiv-1\bmod h$ verify every
entry. Fixedness gives $Jb^{(p)}=\lambda u$ and
$Ju^{(p)}=\lambda^{-1} b$ for some scalar $\lambda\ne0$.

\paragraph{Two columns.}
For right and left null vectors $v,w$ with no zero entries,
consider equal-diagonal matrices killing $v$ on the right and
$w$ on the left. Scaling rows by $w_i$ and columns by $v_i$ gives
zero row and column sums, a four-dimensional space. Its
zero-diagonal kernel is one-dimensional by direct elimination,
so restricting its diagonal to the line spanned by
$n=(w_i v_i)_i$ leaves dimension two. A nonzero rank-one matrix
here cannot have zero diagonal, since both scaled factors sum to
zero and each has at least two nonzero coordinates.
After normalization the scaled factors $a,d$ have sums zero and
$a_i d_i=n_i$. Thus
\[
 \omega=a_0d_1-a_1d_0,\qquad
 \omega^2=\Delta(n)=(n_2-n_0-n_1)^2-4n_0n_1 .
\]
Conversely choose $a_1=1$, $a_0=(n_2-n_0-n_1+\omega)/(2n_1)$,
$a_2=-1-a_0$ and $d_i=n_i/a_i$. The quadratic for $a_0$
excludes $0,-1$ and gives $\sum d_i=0$. This gives at most
two rank-one lines. When $Jw^{(p)}=\lambda v$ and
$Jv^{(p)}=\lambda^{-1}w$, the scaled factors exchange under
Frobenius up to reciprocal constants and cyclic shift. All
three cyclic minors equal $\omega$, so its image is $-\omega^p$.
Thus $\Delta\in\F_p$ and two distinct fixed lines occur precisely
for a nonsquare. They form a basis, so any fixed rank-two member
has unique nonzero rational coefficients in this basis.

Distinct columns have pairwise independent left factors, and
likewise on the right. For a rank-two sum of two such columns,
the annihilators of the two factor spans have no zero entry.
Indeed each span, hence its annihilator, is preserved by
$z\mapsto J^2z^{(p^2)}$, which propagates a zero cyclically.
The summands consequently belong to the preceding pencil. The
scalar diagonal of the sum satisfies the monic cubic $\det M=0$,
giving at most three unordered pairs. Moreover any three distinct
columns have independent left factors and independent right
factors. Otherwise both spans have dimension two by Frobenius,
forcing three rank-one lines in a single pencil. It follows by
matrix factorization that a sum on three distinct columns with
all coefficients nonzero is invertible, even when the underlying
field elements are dependent over $\F_p$.

\paragraph{Counting through one column.}
For $P(x)=ub\tr$ put $A=\adj M$, $Q=b\tr A u$,
$v=A u$, $w=A\tr b$ and $D_x(s)=\Delta((v_iw_i)_i)$.
The determinant identity
$\det(M-cP(x))=\det M-cQ$ forces $c=\det M/Q$.
Conversely if $\det M$ and $Q$ are nonzero, this value leaves
rank two with the indicated null vectors. They satisfy the
reciprocal Frobenius relations above since $\Phi(A)=A$ for
$s\in\F_p$, so all their entries are nonzero. Neither residual
column can equal $x$ by invertibility of $M$. The pencil test
therefore gives, with $\chi$ the quadratic character,
\[
 A_x(y)=\#\{s\in\F_p:\det M\,Q\ne0,\ \chi(D_x(s))=-1\}\le p .
\]
The degrees of $\det M,Q,D_x$ are $3,2,8$ with leading
coefficients $1,3,-3$. Their coefficients lie in $\F_p$ by the
same Frobenius calculation with the indeterminate fixed.

\paragraph{Exceptional squares.}
Assume $p>7$. Put $B=I-zY+z^2\adj Y$,
$m_i=(Bu)_i(B\tr b)_i$. Then $-\Delta(m)/3=z^8 D_x(1/z)/(-3)$.
If $D_x$ is a geometric square, the coefficient of $z^5$ in
the formal square root with constant one vanishes. Each positive
degree term of $m_i$ contains at most one ratio $u_j/u_k$.
The coefficient is therefore Laurent in $x$ with exponents
in $[-5p,5p]$. Reaching $5p$ requires five linear terms using
$u_2/u_1=x^p$, the unique largest ratio exponent.
Writing $T=Y_{12}z x^p$, these terms replace the three entries
by $(1,1-T,1-T)$, whose discriminant is $-3+4T$. The extreme
coefficient is $\binom{1/2}{5}(-4Y_{12}/3)^5\ne0$ since
$\binom{1/2}{5}=7/256$. Clearing $x^{-5p}$ gives at most $10p$
exceptional columns. Else the character bound
\cite[Theorem 5.41]{LN} gives
$|\sum_s\chi(D_x(s))|\le7\sqrt p$ after scaling to monic form.
Removing at most eight roots and five denominator or determinant
zeros gives $A_x(y)=p/2+O(\sqrt p)$ off the exception.

\paragraph{Supports and codegrees.}
Since $\gcd(h,p-1)=1$, columns are projectively distinct.
A dependence scales to $1+a u+b v=0$ with $1,u,v\in H$ distinct
and $a,b\in\F_p^\times$. Taking the $p^3$ power and multiplying
gives $a u^2+(1+a^2-b^2)u+a=0$. Hence $u,v$ lie in the
subgroup $H\cap\F_{p^2}^\times$ of size $\gcd(3,p-2)$.
Such triples span scalar multiples of $\F_{p^2}$. Two such
spaces meeting away from zero coincide, and each contains just
one such triple. Discarding it costs at most $p$ representations
for a fixed $y$. Thus the independent degrees satisfy
\[
 d_y(x)\le p,\qquad
 \sum_x |d_y(x)-p/2|=O(h\sqrt p+p^2),\qquad
 |\mathcal T_y|=\tfrac13\sum_xd_y(x)=p^3/6+O(p^{5/2}).
\]
Deleting $\eta h$ vertices costs at most $\eta hp/2+O(p^{5/2})$
edges, which explains the cutoff $1/3$.

For two prescribed vertices a completion must lie in their span
with $y$, a vector space of dimension three if a completion
exists. Its projective plane contains at most four columns.
To prove this, if three are collinear, normalize their span to
$\F_{p^2}$ and take one further column $z$. For
$a+bz\in H$ with $a\in\F_{p^2}$ and $b\in\F_p$, the norm equation
gives
$b a^p z^2+(a^{p+1}+b^2-1)z+ab=0$.
Since $z$ has degree three over $\F_{p^2}$, $ab=0$.
This leaves only the four listed columns.

Otherwise restrict the six embeddings to linear forms $\ell_i$
on the plane over the algebraic closure. They span dimension
three by separability. The products $\ell_i\ell_{i+3}$ coincide
at the columns. At least one difference is nonzero by unique
factorization. A reducible difference gives two lines and at
most four points. Two nonproportional differences with one
irreducible give the same bound by B\'ezout. In the remaining
case the common irreducible conic is Frobenius stable. The
zero divisors $D_i$ of the forms on it satisfy $D_i+D_{i+3}=D$
for a fixed divisor of degree four. Frobenius permutes its at
most four support points and cycles the $D_i$. If its order on
the support is three then $2D_i=D$ for every $i$. Otherwise
the sequence has period dividing both four and six. In either
case there are at most two different divisors. Equal divisors
imply proportional forms by constancy of their ratio on the
projective conic, contradicting span three. This proves the
plane bound and hence pair codegree at most two.

\section*{Data and reproducibility}
The companion archive \texttt{OnlineRepair-Supplement.zip}
is intended for the same repository record as this article.
The \texttt{Columns} directory contains \texttt{prefix\_test.py},
\texttt{sparse.cpp} and the column tables. The cyclic schedules
and prices in Section~\ref{portcert} are the network entries in
\texttt{Storage\_Routes/examples.json}, checked by
\texttt{verify.py} in that directory. Run \texttt{Adversarial/ports.py}
for the shared-port certificate. These finite certificates
concern specified instances.

\section*{Formal verification in Lean}
The supplement \texttt{OnlineRepair\_Lean.zip} contains the Lean~4.29.0
sources, build instructions and axiom reports.
\texttt{Routing.lean} proves Theorem~\ref{res} from the route
equations and capacity bound, with a single slack vector for
all prices. For the six exceptional failures at order $211$ in
Section~\ref{portcert}, \texttt{Network.lean} checks the residual
budgets and exclusions at cap $32$ and all $1{,}020$ supplied
words at cap $33$. A separate Python script compares the lists
with the original data. The interpretation of the finite checks
via Theorem~\ref{res} and the online probability bounds remain
in the mathematical proof.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.

\end{document}